\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,etoolbox}
\usepackage[margin=30mm,top=28mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,needspace}
\usepackage{tikz,fancyhdr}
\usetikzlibrary{calc,arrows.meta,positioning}
\definecolor{ink}{HTML}{193446}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A03919}
\definecolor{blue}{HTML}{3A579C}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Counterexamples to the KNRS Conjecture from Subdivisions of K4},
 pdfauthor={Ruonan Li and Chuandong Xu},
 linktoc=all,bookmarksdepth=2,
 pdfsubject={Locally dense graphs, graph subdivisions and Sidorenko's inequality}}
\setlist{leftmargin=*,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\Tr}{^{\mathsf T}}
\newcommand{\vtx}{\mathrm v}
\newcommand{\edg}{\mathrm e}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\step}[1]{\par\medskip\noindent{\color{ink}\bfseries #1.}\enspace}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{hom}

\DeclareMathOperator{\tw}{tw}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
\LARGE\bfseries\color{ink}Counterexamples to the KNRS Conjecture\\[5pt]
from Subdivisions of \(K_4\)\nobreak\hspace{0.4em}\footnote[2]{Both authors were supported by the
National Natural Science Foundation of China (Grant No.~12571378).}\par}
\medskip
\begin{tabular}{@{}c@{\qquad\qquad}c@{}}
  \large Ruonan Li\textsuperscript{1,2} &
  \large Chuandong Xu\textsuperscript{3}\\[1pt]
  \small\href{mailto:rnli@nwpu.edu.cn}{\texttt{rnli@nwpu.edu.cn}} &
  \small\href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}}
\end{tabular}\par
\smallskip
{\small
\textsuperscript{1}School of Mathematics and Statistics, Northwestern Polytechnical University,\\
Xi'an, Shaanxi 710129, P.R.~China\\[2pt]
\textsuperscript{2}Xi'an-Budapest Joint Research Center for Combinatorics,\\
Northwestern Polytechnical University, Xi'an, Shaanxi 710129, P.R.~China\\[2pt]
\textsuperscript{3}School of Mathematics and Statistics, Xidian University, Xi'an, Shaanxi 710071, P.R.~China\par}
\medskip
{\small 13 December 2026}
\end{center}

\begin{abstract}
Replace the three pairs of opposite edges of a tetrahedron by paths
of lengths $3,4,5$, respectively. The resulting bipartite graph on
22 vertices has fewer homomorphisms into some locally dense graphs
than the random graph prediction, even under the additional assumption
of near regularity. This disproves both the Kohayakawa--Nagle--R\"odl--Schacht
conjecture and its regular version.

More generally, any three distinct positive integer lengths satisfying
the strict triangle inequalities give a counterexample. We construct
nonnegative doubly stochastic kernels $B_j$ whose Gram kernels
$B_jB_j\Tr$ exhibit a high-order negative correlation: every proper
edge subgraph has count tending to one, yet the full count tends
to $1-\eta$ for some fixed $\eta>0$.
In particular, the one-subdivision of a graph need not satisfy
Sidorenko's inequality. Among bipartite graphs the minimum cycle rank
of a counterexample to each conjecture is three.
\end{abstract}

\setcounter{tocdepth}{1}
\pdfbookmark[1]{Contents}{knrs-contents}
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.15em}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

If every large set of vertices spans at least as many edges as one
would expect at density $p$, must the whole graph contain at least
as many copies of each fixed graph as one would expect at density $p$?
The question is particularly natural when every vertex has about the
same degree. We give a negative answer even in this case.

Write $\vtx(H)=|V(H)|$, $\edg(H)=|E(H)|$, and
\[
 t(H,G)=\frac{\Hom(H,G)}{\vtx(G)^{\vtx(H)}}.
\]
This is the probability that an independent uniform choice of an
image in $G$ for each vertex of $H$ sends every edge to an edge.
Graphs are finite, simple and undirected, and hosts are nonempty.
For a fixed $H$, requiring distinct images changes the probability
by $O_H(1/\vtx(G))$.

An $N$-vertex graph $G$ is \emph{$(p,\delta)$-locally dense} if
\[
 \edg(G[S])\ge p|S|^2/2\qquad (S\subseteq V(G),\ |S|\ge\delta N).
\]
It is \emph{$(p,\delta)$-nearly regular} if all but at most $\delta N$
vertices have degree in $[(p-\delta)N,(p+\delta)N]$.
Kohayakawa, Nagle, R\"odl and Schacht asked about labelled copies
in sufficiently large graphs \cite[Question 1]{KNRS}. We use the
homomorphism formulation of Brada\v c, Sudakov and Wigderson
\cite[Definition 1.1 and Conjecture 1.2]{BSW}: for each $H$ and
$p,\varepsilon\in(0,1)$, some $\delta>0$ should ensure
\begin{equation}\label{eq:prediction}
                  t(H,G)\ge p^{\edg(H)}-\varepsilon
\end{equation}
for every $(p,\delta)$-locally dense $G$. The original question
uses $p\binom{|S|}{2}$ in the hypothesis and a relative error in
the conclusion. Our examples meet the stronger density condition
above and have a fixed deficit at fixed $p$, so they also answer
the original question. Brada\v c, Sudakov and Wigderson
\cite[Conjecture 1.8]{BSW} asked whether \eqref{eq:prediction}
holds if $G$ is additionally $(p,\delta)$-nearly regular.
We call the two properties of $H$ \emph{KNRS} and \emph{regular-KNRS},
respectively.

\begin{main}\label{thm:example}
Let $H$ be the graph in Figure~\ref{fig:graph}. There exist fixed
$p,\varepsilon\in(0,1)$ such that for every $\delta>0$ there are
arbitrarily large $(p,\delta)$-locally dense graphs $G$ in which
\emph{every} degree lies in $[(p-\delta)N,(p+\delta)N]$ and
\[
                        t(H,G)<p^{24}-\varepsilon .
\]
\end{main}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round]
\coordinate (A) at (0,4.5);
\coordinate (B) at (-3.8,0);
\coordinate (C) at (3.8,0);
\coordinate (D) at (0,1.48);
\foreach \i/\j/\k/\col in {A/B/3/sea,C/D/3/sea,A/C/4/blue,B/D/4/blue,A/D/5/rust,B/C/5/rust}{
  \draw[\col,thick] (\i)--(\j);
  \pgfmathtruncatemacro{\last}{\k-1}
  \foreach \s in {1,...,\last}{
    \filldraw[draw=\col,fill=white,thick] ($(\i)!\s/\k!(\j)$) circle (2pt);
  }
}
\foreach \i in {A,B,C,D}{\fill[ink] (\i) circle (3.2pt);}
\foreach \y/\k/\col in {3.4/3/sea,2.65/4/blue,1.9/5/rust}{
 \draw[\col,very thick] (3.55,\y)--(4.2,\y) node[right,ink]{\small $\k$ edges};
}
\end{tikzpicture}
\caption{The graph $H(3,4,5)$. Each pair of opposite edges has the
same length. The four solid vertices have degree three; the eighteen
open vertices have degree two. Each face, including the outside face,
has length twelve.}\label{fig:graph}
\end{figure}

\subsection{The family and the kernel theorem}

Colour the edges of $K_4$ by its three perfect matchings. In
$H(a,b,c)$ we replace edges of the three colours by paths of lengths
$a,b,c$, respectively, with all internal vertices new and distinct.
Lengths count edges. Throughout the construction we assume
\begin{equation}\label{eq:lengths}
 a,b,c\in\mathbb Z_{>0}\text{ are pairwise distinct},\qquad
 g=a+b+c,\qquad 2\max(a,b,c)<g.
\end{equation}
In particular the shortest length is at least two: it is greater
than the difference of the other two. The graph is planar with $2g$
edges and $2g-2$ vertices, four of degree three and the rest of degree
two. Its cycles come from the four triangles and the three four-cycles
of $K_4$. The former have length $g$ after subdivision, and each of
the latter has length twice the sum of two of $a,b,c$, strictly more
than $g$. Thus the girth is $g$, and the graph is bipartite exactly
when $g$ is even.

A \emph{kernel} on a finite probability space $(\Omega,\mu)$ is a real
function on $\Omega^2$. We take all atom masses positive. For symmetric
$P$, write
\[
 t(H,P)=\E\prod_{uv\in E(H)}P(X_u,X_v),
 \qquad (X_v)_{v\in V(H)}\ \text{independent with law }\mu.
\]
We use probability weights in all matrix products, so
$P^2(x,y)=\E_Z P(x,Z)P(Z,y)$. A symmetric nonnegative kernel is
\emph{Markov} if $\E_Y P(x,Y)=1$ for every $x$.
The constant kernel of value one is denoted by $J$.
A nonnegative kernel $B$ between two possibly different probability
spaces is \emph{doubly stochastic} if every row and every column
has mean one. Its Gram kernel
\[
             BB\Tr(x,x')=\E_Y B(x,Y)B(x',Y)
\]
is Markov and \emph{completely positive}: the factors in this Gram
representation are nonnegative. Neither $B$ nor $BB\Tr$ need be
bounded by one.

\begin{main}[The kernel theorem]\label{thm:kernel}
Let $H=H(a,b,c)$ satisfy \eqref{eq:lengths}. There are $\eta\in(0,1)$
and finite nonnegative doubly stochastic kernels $B_j$ such that,
with $P_j=B_jB_j\Tr$,
\begin{align}
 t(H,P_j)&\longrightarrow 1-\eta, \label{eq:deficit}\\
 t(F,P_j)&\longrightarrow 1
   &&\text{for every proper edge subgraph $F$ of $H$},\label{eq:proper}\\
 \norm{P_j^s-J}_\infty&\longrightarrow 0
   &&\text{for each fixed integer $s>g$}.\label{eq:mix}
\end{align}
Here a proper edge subgraph omits at least one edge; isolated vertices
may be retained or discarded. In \eqref{eq:mix} the power is by kernel
composition and the norm is the maximum over all pairs of states.
\end{main}

\Needspace{10\baselineskip}
\step{A negative correlation of order $2g$}
For the 22-vertex example, deleting \emph{any} one of the 24 edges
makes the limiting deficit disappear. The same holds if we delete
more edges, even if we retain an entire face or several cycles.
To isolate the effect, write $Z_{uv}=P_j(X_u,X_v)-1$, where the
vertex samples are independent as above. Each $Z_{uv}$ has mean
zero. For every nonempty $S\subseteq E(H)$, Theorem~\ref{thm:kernel}
gives
\[
 \lim_{j\to\infty}\E\prod_{uv\in S} Z_{uv}
   =\begin{cases}
      0, & S\subsetneq E(H),\\
      -\eta, & S=E(H).
     \end{cases}
\]
Indeed, expanding the product gives the alternating sum of the
counts on $T\subseteq S$, with coefficients $(-1)^{|S|-|T|}$.
The constant terms cancel. The only count whose limit differs
from one is the count on $E(H)$ itself. Thus the negative sign
appears in a single mixed moment of all $2g$ edge variables.
This concerns products using each edge at most once; it does not
assert independence of smaller families.

The mixing estimate \eqref{eq:mix} has a different use. It lets
us join other parts of a graph to this example by long paths,
without knowing how many states the kernel will have.

\subsection{Consequences}

Theorem~\ref{thm:example} will follow by scaling just one of these
kernels to take values in $[0,1]$. The same argument works for every
triple in \eqref{eq:lengths}, including $(2,3,4)$, which gives a
nonbipartite example with 16 vertices and 18 edges.

A bipartite graph $F$ is \emph{Sidorenko} if
$t(F,G)\ge t(K_2,G)^{\edg(F)}$ for every finite graph $G$.
This is the restriction of Sidorenko's integral inequality
\cite[p.~51, (1)]{Sid91}, \cite[Conjecture 1]{Sid93} to the step
kernels of finite graphs.
For $n\ge1$, let $S_n(F)$ replace every edge of $F$ by a path of
length $n$; in particular $S_2(F)$ is the one-subdivision of $F$.
The lengths $na,nb,nc$ still satisfy \eqref{eq:lengths}.

\begin{corollary}\label{cor:fail}
Every $H(a,b,c)$ as in \eqref{eq:lengths} fails both KNRS properties.
If $g$ is even, it also fails Sidorenko's inequality. In particular,
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H(3n,4n,5n)$ fails all three properties for every $n\ge1$;
\item $S_2(H(2,3,4))=H(4,6,8)$ is not Sidorenko.
\end{enumerate}
\end{corollary}

Part (ii) answers Problem~1.5 of Conlon, Kim, Lee and Lee \cite{CKLL}
in the negative. The same graph refutes Conjecture~4.1 of Im, Li
and Liu \cite{ILL}, which asks whether every bipartite subdivision
of a Sidorenko graph is Sidorenko. Indeed, $S_2(K_4)$ is Sidorenko
by \cite[Theorem 1.3(i)]{CKLL}. For each original edge of $K_4$,
replace both edges of its path in $S_2(K_4)$ by paths of length
$2$, $3$ or $4$, according to its opposite-edge pair. This gives
$H(4,6,8)$. The subdivision of $S_2(K_4)$ is not uniform;
uniform subdivisions preserve the property \cite[Proposition 4.2]{ILL}.

There is a related question about kernels rather than graphs.
Sidorenko \cite[Conjecture 1.2]{Sid} asked whether
\begin{equation}\label{eq:dnn}
                 t(F,P)\ge (\E P)^{\edg(F)}
\end{equation}
for every simple graph $F$ and every bounded doubly nonnegative
kernel $P$ (nonnegative and positive semidefinite). Our finite
kernels are completely positive, hence doubly nonnegative: represent
the two spaces of $B$ by interval partitions of $[0,1]$ with the
prescribed atom masses. Thus \eqref{eq:deficit} disproves
\eqref{eq:dnn} even under this stronger hypothesis.
For fixed $F$, Sidorenko \cite[Theorem 3.5]{Sid} relates the
completely positive case to the bipartite kernel inequality for
$S_2(F)$: integrating out each new vertex gives the factor
$\E_Z B(x,Z)B(y,Z)$. Here the finite graph conclusion follows
directly by applying Theorem~\ref{thm:kernel} to the doubled lengths.

The \emph{cycle rank} of $F$ is
$\beta(F)=\edg(F)-\vtx(F)+\#\{\text{components of }F\}$.
It counts edges outside a spanning forest.
\begin{main}\label{thm:rank}
Among bipartite graphs, the minimum cycle rank of a graph failing
KNRS, regular-KNRS or Sidorenko's inequality is three, for each of
the three properties separately.
\end{main}

The positive side uses known cases of Sidorenko's inequality.
We include the short reduction in Section~\ref{sec:topology}.
The point of the bound is that the four degree-three vertices of our
example already support the first possible failure in cycle rank.
It is not an assertion of minimal order.

\begin{main}\label{thm:minor}
Suppose a finite simple graph $R$ has a $K_4$ minor. For any positive
integer $M$ there is a bipartite subdivision $R'$ of $R$, with every
original edge replaced by a path of length at least $M$, such that
for every integer $n\ge1$ some finite completely positive Markov
kernel $P=BB\Tr$ with $B$ doubly stochastic satisfies
\[
                           t(S_n(R'),P)<1.
\]
In particular, each $S_n(R')$ fails all three properties.
\end{main}
The subdivision $R'$ is chosen once; the witness $P$ may depend
on $n$. The theorem does not say that every subdivision is bad.
It says, for example, that if \emph{all} bipartite subdivisions of
$R$ are Sidorenko, then $\tw(R)\le2$, by the excluded-minor
characterization of treewidth at most two \cite[Theorem 17(ii)]{Bod}.
The same necessary condition holds for either KNRS property.

\subsection{Relation to earlier work}

The placement of the lengths matters even for $K_4$. Uniform
subdivision preserves the regular-KNRS property of the pattern
\cite[Proposition 4.8]{BSW}. Chen, Lin and Ma
\cite[Corollary 1.6]{CLM} proved that every uniform subdivision
of a clique is KNRS. In particular $H(a,a,a)$ is KNRS for every
$a\ge2$. Even some nonuniform subdivisions of cliques are Sidorenko:
Im, Li and Liu \cite[Theorem 1.6]{ILL} allow one common path length
of at least two on the edges at a chosen vertex and one common
even length on all other edges. In our examples each of the four
vertices meets all three lengths.

Lee \cite[Theorems 1.3 and 1.4]{Lee} proved the KNRS property for
unicyclic graphs, cycles with one chord, and certain tree-like
gluings of copies of a fixed odd cycle or complete multipartite graph.
The chord and the two arcs of the cycle form three internally
disjoint paths with the same two endpoints. Li \cite[Theorem 1.1]{Li}
proved the KNRS property for generalized theta graphs, which allow
any number of such paths, and for graphs whose blocks are cliques
or cycles. Our paths join four terminals.

Our starting point is OpenAI's counterexample to Sidorenko's
conjecture \cite[Theorem 1.1]{OA}, a bipartite graph with 35 vertices and 66
edges. We use several ideas of that paper: rank and sign on finite
symmetric matrices, counting subspaces by their intersections, a
distribution on overlapping sets of coordinates, and scores derived
from colour refinement. We describe the corresponding arguments
here, specifying the changes where we use them. Failure of
Sidorenko's inequality alone gives no local density guarantee
on a witnessing host.

We build the nonnegative factor $B$ first. This imposes a constraint:
a feature which contributes between two types necessarily contributes
on their diagonals as well. To deal with it, we use a four-matrix
estimate in the planar dual and an auxiliary conservation equation
on vertex types. The estimate lets us prescribe a negative product
around the tetrahedron; the equation makes it occur more often than
the competing products on the diagonals. Neither part of the proof
requires a computer-assisted inequality check.

\section{From a kernel to finite graphs}\label{sec:finite}

We first justify the passage to the conjectures, including the
quantifiers on the density and the error. Only after this passage
do we construct the kernel.

\begin{proposition}\label{prop:transfer}
Suppose $P=BB\Tr$ for a finite nonnegative doubly stochastic $B$,
and $t(F,P)<1$. Then the conclusion of Theorem~\ref{thm:example}
holds for $F$ with exponent $\edg(F)$. If $F$ is bipartite it is
not Sidorenko.
\end{proposition}

\begin{proof}
For a regular graphon, local density at its mean forces the
centred kernel to be positive semidefinite
\cite[Corollary 2.15]{BSW}. Here we deduce local density directly
from the Gram representation of $P$.

Take $p=1/\max P$. Since $P$ has mean one and is not constant,
$0<p<1$. The kernel $W=pP$ takes values in $[0,1]$, has every row
mean $p$, and satisfies
\begin{equation}\label{eq:local}
 \ip{f}{Wf}=p\norm{B\Tr f}_2^2
           \ge p\big(\E B\Tr f\big)^2=p(\E f)^2
\end{equation}
for every real function $f$ on the first space. Inner products and
norms use the probability measures. Equivalently $P-J$ is positive
semidefinite. If the atoms are represented by intervals of their
respective lengths, the step graphon $W$ is $p$-regular and locally
$p$-dense: take $f$ to be the fraction of each interval in a given
measurable set. Meanwhile
\[
          t(F,W)=p^{\edg(F)}t(F,P)<p^{\edg(F)} .
\]
Choose $\varepsilon>0$ less than one third of this gap, before
choosing $\delta$ or the size of the finite host.

A direct random sample could have slightly too few edges in sets
where \eqref{eq:local} is tight. For fixed $0<\delta<1$, replace
$W$ by
\[
 W_\lambda=(1-\lambda)W+\lambda J,\qquad
 p_\lambda=p+\lambda(1-p).
\]
Take $\lambda>0$ so small that $p_\lambda-p<\delta/3$ and
$t(F,W_\lambda)<p^{\edg(F)}-2\varepsilon$, possible by continuity.
The new row means are $p_\lambda$, and \eqref{eq:local} now holds
with $p_\lambda$ in place of $p$.

Choose $N$ labels $x_i$ independently from the first space. Conditional
on them, put each edge $ij$, $i<j$, in $G$ independently with probability
$W_\lambda(x_i,x_j)$. For a fixed set $S$ of size $s$, apply the
quadratic inequality to the density of its empirical label law relative
to $\mu$. Removing the $s$ possible diagonal terms costs at most $s$:
\[
             2\E[\edg(G[S])\mid (x_i)]\ge p_\lambda s^2-s .
\]
For $s\ge\delta N$ and $N$ large, the slack over $ps^2$ is at least
$(p_\lambda-p)s^2/2$. The lower-tail bound for sums of independent
Bernoulli variables gives failure probability at most
$\exp(-c_{\lambda,p}s^2)$, uniformly in the labels. A union bound
over at most $2^N$ sets suffices. For each vertex, conditional on
its label alone, its degree has distribution
$\mathrm{Bin}(N-1,p_\lambda)$. Another union bound puts every degree
in the required interval with probability tending to one.

Finally, injective maps have expected success probability
$t(F,W_\lambda)$; noninjective maps have total proportion $O_F(1/N)$.
Two map indicators on disjoint image sets are independent, and
the proportion of other pairs is $O_F(1/N)$. Thus $t(F,G)$ converges
in probability to $t(F,W_\lambda)$. All three requirements hold
simultaneously for arbitrarily large $N$. Taking smaller $\delta$
also handles $\delta\ge1$. For a bipartite $F$, the edge density
of these graphs is at least $p$ by taking $S=V(G)$, so they violate
Sidorenko's inequality as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:example} and Corollary~\ref{cor:fail}
assuming Theorem~\ref{thm:kernel}]
Choose a single term of the sequence with $t(H,P_j)<1$ and apply
Proposition~\ref{prop:transfer}. Use the lengths in
Figure~\ref{fig:graph} for the first assertion, and
\eqref{eq:lengths} with the indicated multiples for the others.
The scaling $p$ need not be uniform along the sequence.
\end{proof}

\section{How the construction works}\label{sec:overview}

We explain the two flows and the role of the Gram factorization.
Fix $H=H(a,b,c)$. It helps to keep two edge sets separate. The
six \emph{original edges} form the set $\cE=E(K_4)$. Each $e\in\cE$
is replaced by a path of length $a_e\in\{a,b,c\}$; its individual
edges will be called \emph{steps}. Write $\cF$ for the four faces
of the embedded tetrahedron, including the outside face.
For $F\in\cF$, write $U_F\subset\cE$ for its three original edges
and $\partial F\subset E(H)$ for the $g$ steps around it.

\step{A count that detects faces}
Imagine assigning to every step $\tau$ a sign $\zeta_\tau$ and
a nonnegative translation-invariant kernel $K_{\zeta_\tau}$ of
mean one. Think of some steps as switched off, with kernel $J$.
The first goal is a count which, up to a vanishing error, equals
\begin{equation}\label{eq:face-intro}
    \prod_{F:\ \partial F\ {\rm entirely\ on}}
               \left(1+\prod_{\tau\in\partial F}\zeta_\tau\right).
\end{equation}
A single face of sign $-1$ then kills the count. This is only
an intermediate goal: the signs still distinguish the steps, whereas
our final host must use the same kernel everywhere.

For a translation-invariant kernel the Fourier expansion puts a
frequency on each step. Averaging at a vertex forces the incoming
and outgoing sums of frequencies to agree. In the plane such a flow
is a difference of face potentials. We take symmetric matrices for
frequencies and make rank $k$ cost a factor $q^{-Dk/g}$ per step,
where $q$ is a large prime and $D$ is the matrix size. A single
face carrying a rank-one potential costs $q^{-D}$ around its boundary,
but there are about $q^D$ choices of this potential. This is why
one face contributes on the scale of the constant term.

The difficulty is to rule out larger families of comparable weight
in which the four potentials vary together. Sections~\ref{sec:fourier}
and~\ref{sec:fourpoint} prove that, up to a common translation,
the only contributions of constant order come from choosing zero
or a rank-one matrix independently on each face. Summing these
choices gives \eqref{eq:face-intro}.

\step{A correlation visible only on the full graph}
Take six independent matrix coordinates indexed by $\cE$. A face
now has a label $\beta_F\subseteq\cE$: these are the coordinates
in which its sign product was selected on expanding
\eqref{eq:face-intro}. Across a step separating $F,F'$ we can
correlate $\beta_F$ with $\beta_{F'}$. For example, if the faces
are $123$ and $124$, we want a correlation between
$\{12,13,23\}$ and $\{12,14,24\}$, but no bias for either label
alone. In Section~\ref{sec:half} we arrange exactly this cancellation
using two possible supports for the signs.

When an empty label meets a nonempty label, the term will vanish.
The faces are connected through their common steps. Thus a term
either uses no face at all, giving one, or uses all four and needs
every step. Deleting even one step rules out the second alternative.

\step{Why diagonal terms are dangerous}
For a completely positive kernel, the interaction between types
$x$ and $y$ comes from their using a common column of $B$. If
we let just $x$ and $y$ use this column, the column still contributes
between $x$ and itself and between $y$ and itself. We cannot simply
declare these contributions to be zero. Worse, along a subdivided
edge a walk can turn around at its midpoint. Even an odd length is
no protection when a step is allowed to stay at a single type.

Subtract the constant contribution one. Any remaining term needs
every step. If the vertex types have probabilities $\pi_x$ and the
nonconstant mixture at types $x,y$ has weight $w_{xy}$, the weight
available to an assignment $f$ now contains \emph{both} factors
\[
                    \prod_v\pi_{f(v)}
                     \prod_{uv\in E(H)}w_{f(u)f(v)} .
\]
We do not need the randomly chosen types themselves to be likely
to follow the paths of $H$. We arrange instead that this product
is small unless the types recognize the path lengths and distances
to the nearer end. In addition, at every step the two types must
use a common column, or the product vanishes. With both requirements
the four original vertices go to four distinct roles or all to the
same role. We want the former to contribute a negative term large
enough to outweigh the latter, whatever its sign.

\step{Counting the two possibilities}
Add a scalar over a second field $\F_\ell$ to each original edge,
with a linear equation at each original vertex. For distinct roles
the equations are the usual conservation equations of an oriented
$K_4$, one of which is redundant. For a collapsed assignment one
gets, after changes of sign, the unsigned incidence matrix. Its
four rows are independent in odd characteristic. This gives
$\ell^3$ choices against $\ell^2$. The factor $\ell$ is exactly
what we need. Sections~\ref{sec:types} and~\ref{sec:assembly} implement
this comparison with the same probability weight on each choice.
Section~\ref{sec:finish} completes the proof and
Section~\ref{sec:topology} deals with the structural conclusions.

\section{Fourier expansion and planar duality}\label{sec:fourier}

\subsection{A pair of nonnegative densities}

Choose a sufficiently large multiple $D$ of $2g$. How large is
specified by Lemma~\ref{lem:fourpoint} below; $D$ stays fixed.
Let $q$ tend to infinity through primes congruent to $1$ modulo $4$.
Thus $-1$ is a square in $\F_q$. We give the additive group
$\cS=\Sym_D(\F_q)$ of symmetric $D$-by-$D$ matrices uniform
probability. The Fourier transform and convolution conventions are
\[
 \widehat f(T)=\E_{X\in\cS} f(X)\psi(\tr XT),\qquad
 (f*h)(X)=\E_{Y\in\cS} f(X-Y)h(Y),
\]
where $\psi(t)=\exp(2\pi i t/q)$. The trace pairing is nondegenerate:
off-diagonal entries have coefficient two, which is invertible.
In particular
\[
 \E_{X\in\cS}\psi(\tr XT)=\one_{\{T=0\}},\qquad
 f(X)=\sum_{T\in\cS}\widehat f(T)\psi(-\tr XT).
\]
For the first identity, if $T\ne0$, average over an entry of $X$
with nonzero coefficient: the resulting geometric series sums to
zero. For the second, substitute the definition of $\widehat f$
and apply the first identity with the roles exchanged. The sum
over $T$ has no normalizing factor; it cancels the one in the
average defining $\widehat f$. Substituting $X=Y+(X-Y)$ likewise
gives $\widehat{f*h}(T)=\widehat f(T)\widehat h(T)$.

Let $\chi$ be the quadratic character on $\F_q$: it is $1$ on
nonzero squares, $-1$ on nonsquares and $0$ at zero.
Set $m_0=D/g$, an even integer. For each $\xi=\pm1$ choose a
nonsingular symmetric $m_0$-by-$m_0$ matrix $Q_\xi$ with
$\chi(\det Q_\xi)=\xi$; a diagonal matrix suffices. Let $L_\xi$
be the density, relative to uniform measure on $\cS$, of
\[
               U Q_\xi U\Tr,\qquad
 U\text{ uniform in }\F_q^{D\times m_0}.
\]
Thus $L_\xi$ is nonnegative, has mean one, and is even, since we can
multiply $U$ by a square root of $-1$. We will put $L_\xi$ in $B$,
not directly in $P$.

\begin{lemma}\label{lem:gauss}
If $\rk T=k$, then
\[
                 \widehat L_\xi(T)=\xi^k q^{-Dk/(2g)} .
\]
In particular $L_\xi*L_{\xi'}$ depends only on $\zeta=\xi\xi'$.
Writing it as $K_\zeta$, we have
\begin{equation}\label{eq:fourier}
                 \widehat K_\zeta(T)=\zeta^k q^{-Dk/g}.
\end{equation}
\end{lemma}

\begin{proof}
For $u\ne0$, counting square roots gives
$\sum_x\psi(ux^2)=\chi(u)\sum_x\psi(x^2)$.
The last sum is real because $-1$ is a square. Its squared modulus
is $\sum_{x,y}\psi((x-y)(x+y))=q$ by the invertible change of
variables $(x,y)\mapsto(x-y,x+y)$. Write it as $\omega\sqrt q$,
where $\omega=\pm1$.

Diagonalize $T$ and $Q_\xi$ by congruence; the corresponding
invertible row and column operations on $U$ preserve uniformity.
If their nonzero diagonal entries are $t_i$ and $d_j$, respectively,
then $\E_U\psi(\tr(TUQ_\xi U\Tr))$ is the product over $i,j$ of
$\omega\chi(t_i d_j)q^{-1/2}$. The factors involving $t_i$ and
$\omega$ disappear because $m_0$ is even. The remaining sign is
$\chi(\prod_j d_j)^k=\xi^k$. This proves the transform formula,
and convolution gives the rest.
\end{proof}

OpenAI \cite[Eq.~(3.1) and Section 4.1]{OA} conditions a symmetric
matrix on its rank and the determinant sign of its nonsingular part.
Here the sign is prescribed on $Q_\xi$. Sampling $U$ without conditioning
on its rank gives the exact multiplier \eqref{eq:fourier}. In
particular no approximation on a single edge has to be multiplied
by an unbounded kernel on another edge.

\subsection{From steps to four potentials}

For a set $A\subseteq E(H)$ of active steps choose $\zeta_\tau\in
\{1,-1\}$ for $\tau\in A$. For now let the $X_v$ be independent
uniform elements of $\cS$.
\begin{proposition}[Face formula]\label{prop:face}
Uniformly in $A$ and the signs,
\begin{equation}\label{eq:face}
 \E\prod_{\tau=uv\in A} K_{\zeta_\tau}(X_u-X_v)
 =\prod_{F:\,\partial F\subseteq A}
          \left(1+\prod_{\tau\in\partial F}\zeta_\tau\right)+o(1).
\end{equation}
\end{proposition}

We state the rank estimate used in the proof. In the dual $K_4$
the vertices are the faces of the original tetrahedron. Label these
vertices $1,2,3,4$ and put weights $\lambda_{ij}$ on its edges,
equal on opposite edges, with
\begin{equation}\label{eq:weights}
 0<\lambda_{ij}<1/2,\qquad \sum_{j\ne i}\lambda_{ij}=1 .
\end{equation}
Write $\delta(i)$ for the three edges incident with $i$.

\begin{lemma}[Four-point rank sum]\label{lem:fourpoint}
For all sufficiently large fixed $D$ depending on the weights,
the following holds as $q\to\infty$. Let $A_0$ be any set of
dual edges, and let $\sigma_{ij}\in\{1,-1\}$. With
$k_{ij}=\rk(X_i-X_j)$,
\begin{equation}\label{eq:sum}
 \sum_{\substack{X_1=0,\ X_2,X_3,X_4\in\cS\\
                   k_{ij}=0\ \text{if }ij\notin A_0}}
       \ \prod_{i<j}q^{-D\lambda_{ij}k_{ij}}\sigma_{ij}^{k_{ij}}
  =\prod_{i:\,\delta(i)\subseteq A_0}
            \left(1+\prod_{j\ne i}\sigma_{ij}\right)+o(1).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:face} from Lemma~\ref{lem:fourpoint}]
Orient each original edge and all its steps consistently. Expand
the kernels by Fourier inversion, giving inactive steps frequency
zero. If the frequency of $uv$ oriented from $u$ to $v$ is
$T_{uv}$, its character in the inversion formula is
$\psi(-\tr((X_u-X_v)T_{uv}))$. The product at a vertex $v$
therefore contains
\[
 \psi\!\left(\tr\!\left(X_v
      \left(\sum_{u\to v}T_{uv}-\sum_{v\to w}T_{vw}\right)\right)\right).
\]
Averaging over $X_v$ leaves exactly the assignments for which
incoming and outgoing sums agree. In particular the
frequency is constant along a path, and zero on it if even one
step is inactive.

Such assignments are precisely the differences of potentials on
the two sides of each oriented original edge, with one face potential
fixed to zero. Indeed the differences telescope around each vertex.
The map is injective since the dual is connected. For scalar entries
its domain has dimension $4-1=3$, and the flow space has dimension
$6-4+1=3$, as is seen by solving along a spanning tree. Apply this
entry by entry to symmetric matrices.

An original edge $e$ separating faces $i$ and $j$ now has
frequency of rank $k_{ij}$. If the whole path is active, its
contribution is
\[
             q^{-D(a_e/g)k_{ij}}
             \left(\prod_{\tau\text{ on }e}\zeta_\tau\right)^{k_{ij}}.
\]
Take $A_0$ to consist of these dual edges, set $\lambda_{ij}=a_e/g$
and take the sign in parentheses for $\sigma_{ij}$. On a remaining
edge set $\sigma_{ij}=1$. Opposite edges are still opposite in the
dual, and \eqref{eq:lengths} gives \eqref{eq:weights}.
The product over a dual star is the sign around a face. This proves
\eqref{eq:face}; the number of choices of active sets and signs is
fixed independently of $q$.
\end{proof}

For the graph in Figure~\ref{fig:graph}, the three matching weights
are $1/4,1/3,5/12$. A rank-one potential on just one face uses
one path of each length, for a total exponent
$-D(3+4+5)/12=-D$. If only the steps of this face are active
and all signs are positive, \eqref{eq:face} gives a limit of two.
With all steps active and
all signs positive it tends to sixteen. The four face boundaries
are linearly dependent as directed cycles, so one must justify why
their choices can nevertheless be counted independently. This is
the content of the next section.

\section{The four-point estimate}\label{sec:fourpoint}

\subsection{The sixteen main terms}

We prove Lemma~\ref{lem:fourpoint}. First take all six edges and
ignore the signs. Subtracting $X_4$ from all four matrices gives
a bijection from the tuples with $X_1=0$ to those with $X_4=0$:
to reverse it, subtract the new first matrix. Thus we have just
three matrices to count, with no change in the six ranks.

Here is where we expect the mass of the sum to lie. Choose
symmetric matrices $A_1,\ldots,A_4$ of ranks
$\epsilon_1,\ldots,\epsilon_4\in\{0,1\}$, with the nonzero image
lines independent, and put $X_i=A_i-A_4$. Then
\begin{equation}\label{eq:radii}
 k_{ij}=\epsilon_i+\epsilon_j,\qquad
 \prod_{i<j}q^{-D\lambda_{ij}k_{ij}}=q^{-D\sum_i\epsilon_i}.
\end{equation}
Indeed, in a suitable basis each nonzero $A_i$ has just one
nonzero diagonal entry, in its own position. The weight follows
from the unit weighted degrees in \eqref{eq:weights}. Each rank-one
choice gives about $q^D$ possibilities, just enough to pay for
its weight. We will prove that each of these sixteen choices of
radii contributes $1+o(1)$ and that everything else contributes $o(1)$.

The issue is that three matrices can agree on large subspaces
without vanishing there. We count first where they vanish, then
how much extra agreement each pair has. This is a matrix version
of the subspace counting approach of
\cite[Sections 5.1--5.3 and 6--7]{OA}. The useful freedom is that
we can leave one of the three pairs unchecked. We shall use each
of the three resulting bounds with a different weight.

\subsection{How much does pairwise agreement cost?}

Write $E=\F_q^D$ and regard a symmetric matrix $X$ as a map
$E\to E^*$. Its image is the annihilator
$R^\circ=\{\alpha\in E^*:\alpha|_R=0\}$ of its kernel $R$:
symmetry gives inclusion and the dimensions agree. Record the
inverse of $X$ on the quotient $E/R$ by the symmetric form
\[
 f_X(\alpha,\beta)=\beta(x),\qquad Xx=\alpha,\qquad
 \alpha,\beta\in R^\circ .
\]
The value is independent of the choice of $x$, since $\beta$
vanishes on $R$. If $\beta=Xy$, symmetry gives
$\beta(x)=\alpha(y)$. If $Y$ has the same kernel as $X$ and the same
inverse form, then for each $\alpha$ the two preimages agree
modulo $R$, so $X=Y$.

Now let $X,Y$ have kernels $R,T$, respectively. On the space
where the two maps agree, consider
\[
 \ker(X-Y)\longrightarrow (R+T)^\circ,\qquad x\longmapsto Xx=Yx .
\]
Its kernel is $R\cap T$. Each element $\alpha$ of its image
satisfies $f_X(\alpha,\beta)=\beta(x)=f_Y(\alpha,\beta)$ for
all $\beta\in(R+T)^\circ$. Thus $\alpha$ lies in the
\emph{radical} of $f_X-f_Y$ on this common space: it pairs to
zero with every vector there. By rank--nullity this radical has
dimension at least
\begin{equation}\label{eq:agreement}
 t=\dim\ker(X-Y)-\dim(R\cap T).
\end{equation}
In particular $0\le t\le\dim (R+T)^\circ$.

Put $b(h)=h(h+1)/2$. We claim that, given $X$ and $T$, requiring
the extra agreement \eqref{eq:agreement} leaves at most
\begin{equation}\label{eq:inversecount}
 (1+o(1))q^{b(D-\dim T)-b(t)}
\end{equation}
choices for $Y$. All estimates here are for fixed $D$ as
$q\to\infty$. The number of $s$-dimensional subspaces of an
$h$-dimensional space is
\[
 \prod_{\ell=0}^{s-1}\frac{q^h-q^\ell}{q^s-q^\ell}
       =(1+o(1))q^{s(h-s)},
\]
by counting ordered bases. For a symmetric form on this space
to have radical of dimension at least $t$, we can first choose
a $t$-space in the radical and then a form on the quotient.
A symmetric matrix of size $h-t$ has $b(h-t)$ free entries,
so this gives at most
\[
 (1+o(1))q^{t(h-t)+b(h-t)}=(1+o(1))q^{b(h)-b(t)}
\]
forms. For the upper bound allow $f_Y$ to range over \emph{all}
symmetric forms on $T^\circ$, including singular ones. Restriction to
$(R+T)^\circ$ is onto, by extending a basis, and its fibres
have equal size. Subtracting the fixed restriction of $f_X$
therefore leaves the same proportion of choices, at most
$(1+o(1))q^{-b(t)}$. This proves \eqref{eq:inversecount}.

For later use, choosing the kernel first and a form on the
quotient gives
\begin{equation}\label{eq:rankcount}
 \#\{X\in\cS:\rk X=k\}\le (1+o(1))q^{k(D-k)+b(k)}
                      \le (1+o(1))q^{Dk}.
\end{equation}

\subsection{Counting three kernels and three forms}

Let $R_i=\ker X_i$ for $i=1,2,3$. Remove the part common to
all three and restrict attention to their span:
\[
 U=R_1\cap R_2\cap R_3,\qquad S=R_1+R_2+R_3 .
\]
Write
\[
 u=\dim U,\qquad d=D-u,\qquad v=D-\dim S,\qquad n=d-v .
\]
In the $n$-dimensional space $S/U$, the subspaces
$L_i=R_i/U$ have zero triple intersection and span the space.
For each cyclic ordering $(i,j,k)$ of $(1,2,3)$ put
\[
 r_i=\dim L_i,\qquad a_i=\dim(L_j\cap L_k),\qquad
 z_i=n-\dim(L_j+L_k)=n-r_j-r_k+a_i .
\]
Thus $a_i$ measures the overlap of the other two kernels and
$z_i$ measures how much of the span they miss. Write
\[
 A=\sum_i a_i,\qquad Z=\sum_i z_i,\qquad w=\sum_i r_i-n-A .
\]
Here $w\ge0$. Indeed, the addition map from
$L_1\oplus L_2\oplus L_3$ onto $S/U$ has kernel of dimension
$\sum_i r_i-n$. Each pairwise intersection gives a space of
relations, for example $(0,y,-y)$ for $y\in L_2\cap L_3$.
The three spaces of relations are independent: any cancellation
would put each participating vector in all three $L_i$.
Substituting $\sum_i r_i=n+A+w$ in the formula for $z_i$, then
summing over $i$, gives
\begin{equation}\label{eq:parameters}
 r_i=A-a_i+w+z_i,\qquad d=A+Z+2w+v .
\end{equation}

For the two matrices $X_j,X_k$, record the extra agreement
$t_i$ of \eqref{eq:agreement} and how far it falls short of
the maximum allowed by their kernels:
\[
 t_i=\dim\ker(X_j-X_k)-u-a_i,\qquad x_i=v+z_i-t_i .
\]
Indeed $\dim(R_j+R_k)^\circ=v+z_i$, so $0\le x_i\le v+z_i$.
These dimensions determine the six ranks:
\begin{equation}\label{eq:k}
                k_{i4}=d-r_i,\qquad k_{jk}=d-a_i-t_i .
\end{equation}

\step{The positions of the kernels}
Fix all the above dimensions, calling them a \emph{profile}.
To choose $U$ in $E$ and then $S/U$ in $E/U$ costs exponents
$ud$ and $nv$ in the subspace count. Next choose the three
pairwise intersections in $S/U$, at cost $\sum_i a_i(n-a_i)$.
The space $L_i$ must contain the two intersections of dimensions
$a_j,a_k$. Their sum is direct, so in the quotient by this sum
we have to choose a space of dimension $r_i-a_j-a_k=w+z_i$ and
codimension $n-r_i$. These choices recover the original kernels
by taking preimages in $S$. Dropping any further restrictions
only increases the count. Hence the number of kernel triples is
at most $(1+o(1))q^P$, where
\begin{equation}\label{eq:positions}
 P=ud+nv+\sum_i a_i(n-a_i)+\sum_i(w+z_i)(n-r_i).
\end{equation}

\step{The forms on the images}
Fix $i$. Choose $X_i$ first, in at most $q^{b(d-r_i)}$ ways.
Apply \eqref{eq:inversecount} to $X_j$ and $X_k$ separately,
comparing each with $X_i$. Their extra agreements with $X_i$
are $t_k$ and $t_j$. We need not impose the agreement $t_i$
between $X_j$ and $X_k$. Thus the number of triples of matrices
with this profile is at most $(1+o(1))q^{C_i}$, where
\begin{equation}\label{eq:cost}
 C_i=P+\sum_{\ell=1}^3 b(d-r_\ell)-b(t_j)-b(t_k).
\end{equation}
All three bounds concern the same profile. In particular we
can use the smallest of the three exponents.

\subsection{Matching the count to the weights}\label{sec:boundary}

Let $\lambda_i=\lambda_{i4}=\lambda_{jk}$ and put
$m_i=k_{i4}+k_{jk}$. The weight of each triple is $q^{-B}$,
where $B=D\sum_i\lambda_i m_i$. We need $B$ to exceed the
counting exponent except at the main terms. The reason for
leaving the pair $j,k$ unchecked in $C_i$ now becomes apparent:
at the boundary weight with $\lambda_i=0$ and
$\lambda_j=\lambda_k=1/2$, the rank $k_{jk}$ is not charged
either. Write
\[
 B_i=\tfrac D2(m_j+m_k),\qquad
 \theta_i=1-2\lambda_i .
\]
The three boundary weights form a triangle. By \eqref{eq:weights}
we are in its interior: $\theta_i>0$, $\sum_i\theta_i=1$, and
$B=\sum_i\theta_i B_i$. In particular
\begin{equation}\label{eq:interpolated}
 B-\min_i C_i\ \ge\ \sum_i\theta_i (B_i-C_i).
\end{equation}

\step{The saving at one boundary weight}
Fix $i$ and abbreviate
\[
 p=x_j+x_k,\qquad e=x_j-x_k,\qquad h=z_j-z_k,\qquad
 s_i=w+z_i+p/2 .
\]
By \eqref{eq:parameters} and \eqref{eq:k},
$m_i=d+Z+w-2z_i+x_i$, so $B_i=D(d+s_i)$.
We claim that
\begin{align}
 B_i-C_i={}&\tfrac12\sum_\ell a_\ell^2+\tfrac32 w^2+z_i^2
         +(u+A)s_i+2wz_i+\tfrac12(2w+z_i)p \notag\\
 &+\tfrac14\big[v^2+h^2+(p-v)^2+(e-h)^2\big]
         -\tfrac12(d+z_i+w+p). \label{eq:squares}
\end{align}
To check the identity, expand $b(y)=(y^2+y)/2$ in \eqref{eq:cost}.
The linear loss is
$\big(\sum_\ell(d-r_\ell)-t_j-t_k\big)/2=(d+z_i+w+p)/2$.
For the quadratic terms subtract $ud$ from both $B_i$ and $P$.
What remains to expand is
\begin{align*}
 &d^2+(u+d)s_i-nv-\sum_\ell
 \left[a_\ell(n-a_\ell)+(w+z_\ell)(n-r_\ell)
                         +\tfrac12(d-r_\ell)^2\right]
       +\tfrac12(t_j^2+t_k^2).
\end{align*}
Use $n-r_\ell=a_\ell+w+Z-z_\ell$, $d=n+v$ and
$t_\ell=v+z_\ell-x_\ell$. The products $a_\ell z_\ell$ cancel.
Collecting terms gives the first line of \eqref{eq:squares}
plus
$\tfrac12(v^2+h^2-vp-he+x_j^2+x_k^2)$.
Since $2(x_j^2+x_k^2)=p^2+e^2$, completing the two squares
gives the second line apart from the linear loss.

\step{Which profiles can survive?}
The loss is at most $2d$, since $p\le 2v+z_j+z_k$.
All other terms on the right of \eqref{eq:squares} are
nonnegative. In particular,
\[
 B_i-C_i+2d\ \ge\
   \tfrac14(a_i^2+z_i^2+v^2+w^2)+u s_i.
\]
Set $\delta=\min_i\theta_i>0$. Summing and using
\eqref{eq:interpolated} gives
\begin{equation}\label{eq:gain}
 B-\min_i C_i\ \ge\
 \delta\left[\frac{d^2}{44}+u\left(3w+Z+\sum_i x_i\right)\right]-2d .
\end{equation}
Indeed $\sum_i s_i=3w+Z+\sum_i x_i$ and Cauchy--Schwarz
applied to $d=\sum_i a_i+\sum_i z_i+v+2w$ gives
$d^2\le 11(\sum_i a_i^2+\sum_i z_i^2+v^2+w^2)$.

There are only finitely many profiles for fixed $D$. Each with
$B>\min_i C_i$ contributes $o(1)$. For any remaining profile,
\eqref{eq:gain} first gives $d\le 88/\delta$. Thus $u=D-d$
can be made arbitrarily large by our initial choice of $D$.
Since $3w+Z+\sum_i x_i$ is a nonnegative integer, the same
inequality forces
\[
             w=0,\qquad z_i=x_i=0\quad(i=1,2,3)
\]
for all sufficiently large $D$ depending only on the weights.
Now $t_i=v$, and \eqref{eq:squares} simplifies to
\[
 B_i-C_i=\sum_\ell\binom{a_\ell}{2}+\binom v2 .
\]
Consequently $a_1,a_2,a_3,v$ must all be zero or one. By
\eqref{eq:k} the ranks are $k_{i4}=a_i+v$ and $k_{jk}=a_j+a_k$.
These are precisely \eqref{eq:radii} with
$(\epsilon_1,\epsilon_2,\epsilon_3,\epsilon_4)=(a_1,a_2,a_3,v)$.

\subsection{Why each coefficient is one}\label{sec:survive}

The six ranks in \eqref{eq:radii} recover the radii, since
$2\epsilon_i=k_{ij}+k_{ik}-k_{jk}$ for distinct $i,j,k$.
For fixed radii there is at most one surviving profile: all
its dimensions are now determined by $a_1,a_2,a_3,v$ and $D$.
The leading constants in the subspace counts were one, and
$C_i=B_i$ for this profile. Hence the total weight at these
six ranks is at most $1+o(1)$, including the negligible profiles.

For the lower bound take the matrices $A_i$ from the start of
this section. There are $q^D-1$ rank-one symmetric matrices:
for each of the $(q^D-1)/(q-1)$ image lines, a fixed generator
$\alpha$ gives the $q-1$ forms $c\alpha\alpha\Tr$, $c\ne0$.
For $D\ge4$, a proportion $1-o(1)$ of the choices have independent
nonzero image lines, since at each step the preceding lines span
a proper subspace.

Crucially, the translation $X_i=A_i-A_4$ does not count any
tuple twice. Write $V_i=\operatorname{im} A_i$, allowing $V_i=0$.
Independence gives
\[
 \operatorname{im}(X_i-X_j)=V_i\oplus V_j,\qquad
 V_i=\bigcap_{j\ne i}\operatorname{im}(X_i-X_j).
\]
Thus the differences recover all four spaces. Projecting the
values of $X_i-X_j$ onto $V_i$ along $V_j$ then recovers $A_i$.
We have found $(1+o(1))q^{D\sum_i\epsilon_i}$ distinct tuples,
each of weight $q^{-D\sum_i\epsilon_i}$. This proves the matching
lower bound.

\begin{proof}[Completion of Lemma~\ref{lem:fourpoint}]
An edge outside $A_0$ forces both its radii to vanish. Thus only
vertices whose entire star is present can have radius one.
The sign for a radius vector is
\[
        \prod_{i<j}\sigma_{ij}^{\epsilon_i+\epsilon_j}
         =\prod_i\left(\prod_{j\ne i}\sigma_{ij}\right)^{\epsilon_i}.
\]
The preceding absolute estimates still bound the discarded terms
after imposing the zero distances and restoring the signs.
Summing independently over the allowed radii proves
\eqref{eq:sum}.
\end{proof}

\section{Correlating adjacent faces through a nonnegative factor}
\label{sec:half}

The preceding calculation treats one copy of $\cS$. We now use
$\cX=\cS^{\cE}$ with independent uniform coordinates. These
coordinates, indexed by the six original edges, will serve as a
common alphabet for the four faces. We use OpenAI's coordinate
expansion and two-support sign law \cite[Sections 3.2--3.3,
Eqs.~(3.12)--(3.14)]{OA}. Their two sets have sizes seven and six;
ours have sizes five and four. We apply the law on each side of a
Gram product. This is what allows us to keep the factor nonnegative.

\subsection{The two supports}

Fix $e\in\cE$ with incident faces $F,F'$. Write
\[
 M_e=U_F\cup U_{F'},\qquad
 \Gamma_e=U_F\triangle U_{F'}=M_e\setminus\{e\}.
\]
The sizes are five and four. Fix $0<\theta<1$.
For $\sigma\in\{1,-1\}$, choose a random subset $S$ and signs
$(\xi_\gamma)_{\gamma\in S}$ as follows:
\begin{enumerate}
\item Choose $S=M_e$ or $S=\Gamma_e$ with equal probability.
\item Conditional on $S$, assign a sign vector $\xi$ probability
\begin{equation}\label{eq:bias}
 2^{-|S|}\left(1+\nu_S\sigma\theta
                       \prod_{\gamma\in\Gamma_e}\xi_\gamma\right),
 \qquad \nu_{M_e}=1,\quad \nu_{\Gamma_e}=-1 .
\end{equation}
\end{enumerate}
Both distributions are positive and sum to one by cancellation of
the sign product. For any $\beta\subseteq\cE$ put
\[
 \phi_\beta=\begin{cases}
 \prod_{\gamma\in\beta}\xi_\gamma,&\beta\subseteq S,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 A_{e,\sigma}(\beta,\beta')=\E[\phi_\beta\phi_{\beta'}].
\]
In particular $\phi_\varnothing=1$.

\begin{lemma}\label{lem:overlap}
Every nonempty $\beta$ has $\E\phi_\beta=0$. In particular
$A_{e,\sigma}(\beta,\beta')=0$ for disjoint labels unless both
are empty. Also,
\[
                 A_{e,\sigma}(U_F,U_{F'})=\sigma\theta/2.
\]
Every entry of $A_{e,\sigma}$ is independent of $\sigma$ or
proportional to $\sigma$, and vanishes unless
$\beta\cup\beta'\subseteq M_e$.
\end{lemma}

\begin{proof}
On a fixed support, a product of distinct signs has zero mean
unless the index set is empty or $\Gamma_e$, by \eqref{eq:bias}.
The mean for $\Gamma_e$ cancels between the two supports.
For disjoint labels $\phi_\beta\phi_{\beta'}=\phi_{\beta\cup\beta'}$.
In general both labels must fit in the support; then the product
uses precisely their symmetric difference. For $U_F,U_{F'}$
this difference is $\Gamma_e$, but their union needs the larger
support. Only its positive-bias branch remains, with probability
$1/2$. The same calculation gives the final assertion.
\end{proof}

For example, a sign bias on $\{13,23,14,24\}$ alone would also
affect the expectation of that label by itself. The opposite bias
on the smaller support cancels this unwanted mean without changing
the product for the two triangles through $12$. The shared
coordinate $12$ is essential even though its sign is squared out.

\subsection{Joining two halves}

Define the following nonnegative even density of mean one on $\cX$:
\begin{equation}\label{eq:half}
 V_{e,\sigma}(X)=\E_{S,\xi}
                   \prod_{\gamma\in S}L_{\xi_\gamma}(X^\gamma).
\end{equation}
Consider two such densities and integrate out their common variable:
\begin{equation}\label{eq:joined}
 \E_Z V_{e,\sigma}(X-Z)V_{e,\sigma'}(X'-Z)
       =(V_{e,\sigma}*V_{e,\sigma'})(X-X').
\end{equation}
Evenness gives the equality. Conditional on independent choices
$(S,\xi),(S',\xi')$ for the two halves, each coordinate in $S\cap S'$
contributes $K_{\xi_\gamma\xi'_\gamma}$ by Lemma~\ref{lem:gauss};
each other coordinate contributes one. The resulting sign product
for a label $\beta$ is therefore $\phi_\beta\phi'_\beta$. In particular
the joint moment of two labels is
\begin{equation}\label{eq:paired}
 C_{e,\sigma,\sigma'}(\beta,\beta')
     = A_{e,\sigma}(\beta,\beta') A_{e,\sigma'}(\beta,\beta').
\end{equation}
This is an entrywise product. It is unchanged on replacing both
signs by their negatives. At the two prescribed faces its value is
$\sigma\sigma'\theta^2/4$.

\begin{proposition}[Expansion by face labels]\label{prop:labels}
For each step $\tau$ independently, use a mixture of the constant
kernel $J$ and kernels of the form \eqref{eq:joined}. The choice
of $e,\sigma,\sigma'$ need not agree with the location of the step.
Let $C_\tau$ be the same mixture of \eqref{eq:paired} and
the array which is one at $(\varnothing,\varnothing)$ and zero
elsewhere. Write $F_\tau,F'_\tau$ for the faces on either
side of $\tau$. For independent uniform $X_v\in\cX$, the
integral of the product of the step kernels is
\begin{equation}\label{eq:labels}
 1+\sum_{\substack{\beta_F\subseteq\cE,\ \beta_F\ne\varnothing\\
                            (F\in\cF)}}
      \prod_{\tau\in E(H)}
             C_\tau(\beta_{F_\tau},\beta_{F'_\tau})+o(1).
\end{equation}
If any step is replaced by $J$, only $1+o(1)$ remains.
\end{proposition}

\begin{proof}
Sample the mixture and the two sign choices at each step.
For coordinate $\gamma$, use Proposition~\ref{prop:face} with
the steps active precisely when $\gamma$ belongs to both sampled
supports. Expand the product over coordinates and faces.
Let $\beta_F$ consist of those coordinates on which the sign
product for $F$ was selected. For example, a coordinate selected
on both sides of a step must be active there, but its two copies
of the sign multiply to one. The indicators and signs at a step
are exactly the two label factors in \eqref{eq:paired}. Averaging
independently over the step choices gives the displayed product.
Errors are uniform because there are only six coordinates and
finitely many sign and support patterns, with bounded limiting
integrals.

By Lemma~\ref{lem:overlap}, an empty and a nonempty label cannot
meet across any step in a nonzero term. The face adjacency graph
is connected. Thus the all-empty choice contributes one, and all
other surviving choices have every label nonempty. A constant step
forces its two labels to be empty.
\end{proof}

\subsection{Which labels survive on correctly placed paths?}

Suppose for the moment that every step on the path replacing $e$
uses \eqref{eq:joined} with this same $e$, and there is no constant
part. In a nonzero term with nonempty labels we must have
\[
            \beta_F\subseteq\bigcap_{e\in U_F}M_e=U_F.
\]
To see the equality, an edge outside $U_F$ belongs to just two of
the three other faces. For the third one, say $F'$, the union of
$U_F$ and $U_{F'}$ misses that edge. This union is one of the
three $M_e$ in the intersection.

Each adjacent pair of labels must intersect by
Lemma~\ref{lem:overlap}. The only possible common coordinate is
the edge shared by the two faces. Consequently $\beta_F=U_F$
for all four faces. Each step gives a factor of magnitude
$\theta^2/4$. If precisely one of the half-kernel signs on the
whole graph is negative, the nonconstant part of \eqref{eq:labels}
is therefore
\begin{equation}\label{eq:negative}
                         -(\theta^2/4)^{2g}.
\end{equation}
The same argument works after any simultaneous permutation of
the original edges and faces induced by an automorphism of $K_4$.

We now have a deficit in an experiment that prescribes different
kernels at different steps. It remains to obtain it with one
kernel on one probability space. We will do this by making
\eqref{eq:negative} the dominant contribution after averaging over
vertex types.

\section{Types and the second conservation law}\label{sec:types}

\subsection{Which vertices can be distinguished?}

Start with all vertices of $H$ in a single class. At each round
of colour refinement, record the previous colour of a vertex and
the number of its neighbours of each previous colour. Give vertices
with identical records the same new colour. The partitions refine
and eventually stabilize; see \cite[Definition 3]{KM} for this
formulation.

Write $a_1=a,a_2=b,a_3=c$ and $h_i=\lfloor a_i/2\rfloor$.
The stable classes are:
\begin{itemize}
\item one class of the four degree-three vertices, called junctions;
\item one class $(i,j)$ for each $1\le i\le3$, $1\le j\le h_i$,
consisting of vertices on colour-$i$ paths at distance $j$ from
the nearer junction.
\end{itemize}
Indeed this partition has the same neighbour counts within each
class, so the refinement cannot split it. Conversely the stable
colour of a degree-two vertex determines the unordered distances
to the two ends of its path. In each direction the next colour
is known: at a degree-two vertex delete the previous colour from
the multiset of its two neighbours' colours. Continue to the
first junction. Since the lengths are distinct, their sum determines
the path colour. This proves the description.

Suppose a finite type set $\mathcal T$ has at least one type of
each stable class. A map $f:V(H)\to\mathcal T$ \emph{respects the
classes} if the class of $f(v)$ is that of $v$ for every $v$.
There is no adjacency condition in this definition. We next make
exactly these maps maximize a score. In contrast to an arbitrary
score favouring particular pairs, the score must allow a Gram
factorization later.

\Needspace{10\baselineskip}
\begin{lemma}[Scores]\label{lem:scores}
There are real numbers $s_x$ and a symmetric matrix $(L_{xy})$
depending only on the classes of $x,y\in\mathcal T$, such that
\begin{equation}\label{eq:score}
 \cQ(f)=\sum_{v\in V(H)}s_{f(v)}
                +\sum_{uv\in E(H)}L_{f(u)f(v)}
\end{equation}
is maximized exactly by maps respecting the classes. Moreover
\begin{equation}\label{eq:discount}
           d_{xy}=(L_{xx}+L_{yy})/2-L_{xy}\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
We adapt the neighbour-count score of OpenAI
\cite[Lemma 3.4 and Eq.~(3.18)]{OA}. We need to select stable
classes rather than individual vertices, and the pair scores
must form a Gram matrix.
Initially all scores are zero. In a round write $e_x$ for the
unit coordinate vector of the old colour of a representative of
type $x$ in $H$, and $n_x$ for the vector of counts of its neighbours'
old colours. These are well defined on stable classes. In particular
we count neighbours in $H$, not neighbours of $x$ in any auxiliary
graph of types.

For a small parameter $\epsilon>0$, add to $L$ the Gram matrix of
the vectors
\[
             \epsilon^{1/4}e_x+2\epsilon^{3/4}n_x
\]
and to $s_x$ add $-\epsilon\norm{n_x}^2$. Assume inductively that
the maximizing maps so far preserve the old colours. Among them
the term of order $\epsilon^{1/2}$ is constant. The coefficient of
$\epsilon$ is
\[
 \sum_v\big(2\ip{n_{f(v)}}{n_v}-\norm{n_{f(v)}}^2\big)
      =\sum_v\norm{n_v}^2-\sum_v\norm{n_{f(v)}-n_v}^2 ,
\]
where $n_v$ counts old colours at the neighbours of $v$.
Indeed the sum of $e_{f(u)}$ over $u$ adjacent to $v$ equals
$n_v$. Thus the coefficient is maximized precisely when the next
colours agree. On these maps the remaining term of order
$\epsilon^{3/2}$ is constant as well. By finiteness we can take
$\epsilon$ small enough to preserve all earlier strict gaps and
make the new strict gaps positive. Iterate to stability.
The matrix $L$ is a sum of Gram matrices, so $d_{xy}$ is half a
squared distance. In particular it is zero within each class.
\end{proof}

\subsection{Roles and labels on paths}

Identify the four junctions with $\F_2^2$. The three nonzero elements
$c_1,c_2,c_3$ index the colours so that the colour-$i$ neighbour
of $r$ in $K_4$ is $r+c_i$. Denote this original edge by $e_i(r)$.
Fix an orientation of each of the six original edges and let
$\varepsilon_{ri}$ be $+1$ when $e_i(r)$ points out of $r$ and
$-1$ otherwise. These orientations are a bookkeeping device;
the host will be symmetric.

Choose an odd prime $\ell$, independent of $q$. We use three
different kinds of labels: elements of $\F_2^2$ for roles, elements
of $\F_\ell$ for the new scalar flow, and symmetric matrices over
$\F_q$ for the Fourier calculation. Only the first two occur in
the type set:
\begin{itemize}
\item A junction type is a tuple $(r,z_1,z_2,z_3)$ with role
$r\in\F_2^2$ and $z_i\in\F_\ell$, subject to
\begin{equation}\label{eq:scalar}
                  \sum_{i=1}^3\varepsilon_{ri}z_i=0.
\end{equation}
\item A type in class $(i,j)$ is $(e,j,z)$, with $e$ either of the
two original edges of colour $i$ and $z\in\F_\ell$.
\end{itemize}
Use the following list $\cA$ of allowed unordered pairs of
\emph{distinct} types:
\begin{align*}
 &(r,z_1,z_2,z_3)\quad\text{and}\quad (e_i(r),1,z_i)
                   &&(1\le i\le3),\\
 &(e,j,z)\quad\text{and}\quad(e,j+1,z)
                   &&(1\le j<h_i,\ e\text{ of colour }i).
\end{align*}
Each pair $\alpha\in\cA$ carries one original edge $e(\alpha)$.
No pair in $\cA$ joins two members of the same class.
We call a map \emph{admissible} if it respects the classes and the
ends of every step have either equal types or an allowed pair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.46cm,y=1cm,every node/.style={font=\small}]
\foreach \y/\k in {0/5,1.4/4}{
 \draw[ink,thick] (0,\y)--(\k,\y);
 \foreach \j in {0,...,\k}{
   \pgfmathtruncatemacro{\h}{min(\j,\k-\j)}
   \ifnum\h=0
    \fill[ink] (\j,\y) circle (2.6pt);
    \node[above=3pt] at (\j,\y) {junction};
   \else
    \filldraw[thick,sea,fill=white] (\j,\y) circle (2.5pt);
    \node[above=3pt] at (\j,\y) {$(e,\h,z)$};
   \fi
 }
 \node[left=16pt] at (0,\y) {$a_i=\k$};
}
\draw[rust,line width=1.8pt] (2.06,0)--(2.94,0);
\node[below=3pt,rust] at (2.5,0) {equal types};
\end{tikzpicture}
\caption{An admissible map keeps the same $(e,z)$ along the inside
of a path. At odd length the central step uses the same type twice.
Nothing here yet forces the two junction roles to be distinct.}
\label{fig:paths}
\end{figure}

For an admissible map, consecutive internal vertices on a path must
carry the same $e,z$. This follows from the allowed pairs whenever
the classes differ. At the central step of an odd path the classes
agree, so the types must be equal. When the length is two, the
single internal vertex already carries both data. Consequently,
for each original edge $uv$ of colour $i$, writing $r_u,r_v$ for
the chosen roles, we have
\begin{equation}\label{eq:role}
                  r_v-r_u\in\{0,c_i\},\qquad z_i(u)=z_i(v).
\end{equation}
Conversely these conditions, together with \eqref{eq:scalar} at
every junction, determine a unique admissible extension to all
internal vertices: use $e=e_i(r_u)=e_i(r_v)$ and the common scalar
on the given path.

\subsection{An extra degree of freedom}

\begin{lemma}\label{lem:flow}
There are exactly $4\ell^3$ admissible maps with distinct junction
roles, and exactly $4\ell^2$ with a single junction role. There
are no others.
\end{lemma}

\begin{proof}
The changes of role around a triangle sum to zero in $\F_2^2$.
They are selected from the three distinct nonzero elements, each
of which can be replaced by zero according to \eqref{eq:role}.
Only the empty selection and the full selection sum to zero.
Since triangles share edges, either all changes vanish or all
changes are the prescribed differences. Thus the role map on
the original vertices is constant, or it is $u\mapsto u+b$ for
some $b\in\F_2^2$. There are four choices in each case.

Fix such a map. The scalar variables now consist of six numbers,
one per source edge. For a translation, after relabelling the
vertices and edges, the four equations \eqref{eq:scalar} have
the oriented incidence matrix of $K_4$. Its rank is three: the
rows sum to zero and the columns of a spanning tree are independent
by successively removing leaves. There are $\ell^{6-3}$ choices.

For a constant role, both ends of a given edge see the same sign.
Multiplying columns by signs gives the unsigned incidence matrix.
A left null vector must change sign across each edge, so the
triangle and odd characteristic force it to be zero. The rank
is four and there are $\ell^{6-4}$ choices. The unique extension
observed above finishes the count.
\end{proof}

In particular the two behaviours, indistinguishable to the class
scores, occur in a ratio we can choose as large as we need. To use
this fact we have to verify that the kernel gives each admissible
map the same weight, including the steps with equal endpoint types.

\section{Assembling the completely positive kernel}\label{sec:assembly}

\subsection{A choice of signs and weights}

Set $m=|\cA|$. The first finite probability space consists of
$(x,X)\in\mathcal T\times\cX$, the second of
$(\alpha,Z')\in\cA\times\cX$. The matrix coordinates are independent
and uniform; $\alpha$ is uniform, and $x$ has probability
\[
               \pi_x=\frac{\exp(\rho s_x)}{\mathcal Z},
        \qquad \mathcal Z=\sum_{x\in\mathcal T}\exp(\rho s_x),
\]
where $\rho>0$ will be chosen after $\ell$, but before $q$.
Use scores from Lemma~\ref{lem:scores} and set $L_*=\max_{x,y}L_{xy}$.

For every incidence $x\in\alpha$ specify a sign $\sigma_{x\alpha}$.
Fix one role $r_*$ and one colour $i_*$. Put a minus sign precisely
when $x$ is a junction of role $r_*$ and $e(\alpha)$ has colour
$i_*$. All other signs are positive. Thus each translation of
the roles encounters exactly one negative incidence: at the
unique junction of role $r_*$ on its first step of colour $i_*$.

For $\alpha=\{x,y\}\in\cA$ we want the two endpoint coefficients
to multiply to $\exp(\rho(L_{xy}-L_*))$. Merely splitting this
exponent evenly could give too much weight on a diagonal. Instead
split the nonnegative difference in \eqref{eq:discount}:
\[
 b_{x\alpha},b_{y\alpha}\ge0,\qquad
 b_{x\alpha}+b_{y\alpha}=2d_{xy}.
\]
Call $(i,h_i)$ a \emph{middle class} when $a_i$ is odd.
If $x$ belongs to a middle class, set $b_{x\alpha}=0$ and put
the entire cost on $y$, and conversely for $y$. An allowed pair
has at most one such end. Otherwise set both costs equal to $d_{xy}$.
For incidences define
\begin{equation}\label{eq:r}
 r_{x\alpha}=\exp\!\left(\tfrac{\rho}{2}
                       (L_{xx}-L_*-b_{x\alpha})\right).
\end{equation}
Each coefficient lies in $(0,1]$. In particular the product along
an allowed pair is exactly the one required. At a middle type $x$
the square $r_{x\alpha}^2$ has no additional charge $b_{x\alpha}$;
this will restore the intended exponent for a central step.

\subsection{The factor and its Gram kernel}

Set
\begin{equation}\label{eq:B}
 B((x,X),(\alpha,Z'))=
 \begin{cases}
  1+r_{x\alpha}\big(V_{e(\alpha),\sigma_{x\alpha}}(X-Z')-1\big),
                                      &x\in\alpha,\\
  1,                                   &x\notin\alpha .
 \end{cases}
\end{equation}
This is nonnegative by convexity. For any fixed $x,\alpha$ the
average over either matrix variable alone is one. Hence both
marginals are one, including with the nonuniform probabilities
$\pi_x$. Take $P=BB\Tr$ with the measure on the second space.
We use the full product probability measure on the first space
when counting in $P$.

For fixed endpoint types $x,y$, the part of $P$ in the matrix
variables is a mixture of $J$ and the joins \eqref{eq:joined}.
Indeed, for each $\alpha$ the linear terms in $V-1$ integrate to
zero, leaving a constant plus a product of the two coefficients
times the join minus one. More explicitly, the join indexed by
$\alpha$ has mixture weight
\begin{equation}\label{eq:mixture}
          w_{xy,\alpha}=m^{-1}r_{x\alpha}r_{y\alpha}
                 \quad\text{if }x,y\in\alpha,
\end{equation}
and weight zero otherwise. The remaining mass is at $J$. Put
$w_{xy}=\sum_\alpha w_{xy,\alpha}$. If $x\ne y$, then
\begin{equation}\label{eq:off}
 w_{xy}=\begin{cases}
       m^{-1}\exp(\rho(L_{xy}-L_*)),&\{x,y\}\in\cA,\\
       0,&\text{otherwise}.
       \end{cases}
\end{equation}
If $x=y$, then
\begin{equation}\label{eq:on}
 w_{xx}=m^{-1}\sum_{\alpha\ni x}
         \exp(\rho(L_{xx}-L_*-b_{x\alpha}))
       \le\exp(\rho(L_{xx}-L_*)).
\end{equation}
Notice that \eqref{eq:on} alone bounds all diagonal steps in
assignments of lower score. At maximum score we need its exact
value.

\begin{lemma}\label{lem:middle}
For a middle type $x=(e,h_i,z)$,
\[
         w_{xx}=\frac{N_i}{m}\exp(\rho(L_{xx}-L_*)),\qquad
 N_i=\begin{cases}1,&h_i>1,\\2\ell,&h_i=1.\end{cases}
\]
Every join in this mixture has the same array
$C_{e,+1,+1}$ in \eqref{eq:paired}.
\end{lemma}

\begin{proof}
The costs at $x$ are all zero. If $h_i>1$, the only incident
pair uses $(e,h_i-1,z)$. If $h_i=1$, the two possible roles are
the endpoints of $e$. At each, prescribing $z_i=z$ leaves exactly
$\ell$ choices for the other two entries by \eqref{eq:scalar}.
All these columns use $e$ and join the same half with itself.
The square of an entry of $A_{e,\sigma}$ is independent of $\sigma$
by Lemma~\ref{lem:overlap}.
\end{proof}

In Figure~\ref{fig:graph}, each of the two paths of length three
therefore contributes a multiplicity $2\ell$ at its centre, each
path of length five contributes one, and there is no equal-type
step on either path of length four. Crucially these multiplicities
are the same for translations and for constant role maps.

\section{Proof of the kernel theorem}\label{sec:finish}

\subsection{The sign of the full count}

Condition on the type assignment $f:V(H)\to\mathcal T$.
The matrix variables at the vertices are still independent and
uniform. The mixtures in \eqref{eq:mixture} are now fixed at each
step, so we may apply Proposition~\ref{prop:labels}. The all-empty
term gives one after averaging over the types. Denote the sum of
the nonempty terms for this assignment, \emph{including} its type
probability, by $D_f$. To make explicit where the score enters,
for nonempty labels $\beta,\beta'$ put
\[
 T_{xy}(\beta,\beta')=
   \sum_{\substack{\alpha\in\cA\\ x,y\in\alpha}}
      w_{xy,\alpha}\,
      C_{e(\alpha),\sigma_{x\alpha},\sigma_{y\alpha}}(\beta,\beta').
\]
Here $\alpha$ indexes a common column type, not a step of the
source. There is no constant-kernel term in this sum, since $J$
requires both labels to be empty. With $F_{uv},F'_{uv}$ the two
faces at a step $uv$, \eqref{eq:labels} gives
\[
 D_f=\left(\prod_v\pi_{f(v)}\right)
     \sum_{\substack{\varnothing\ne\beta_F\subseteq\cE\\ (F\in\cF)}}
     \prod_{uv\in E(H)}
     T_{f(u)f(v)}(\beta_{F_{uv}},\beta_{F'_{uv}}).
\]
Thus
\begin{equation}\label{eq:total}
               t(H,P)=1+\sum_f D_f+o_q(1).
\end{equation}
The $D_f$ do not depend on $q$. Omitting a step replaces its kernel
by $J$, so the same proposition already gives \eqref{eq:proper}.
Thus $\sum_f D_f$ is precisely the limiting centred product of
all $2g$ edge variables in Section~\ref{sec:intro}. It remains to
show that this sum is strictly negative.

Put $N_H=\vtx(H)$, $m_H=\edg(H)$ and $Q_*=\max_f\cQ(f)$. Each
entry in \eqref{eq:paired} has absolute value at most one. The
number of label assignments is at most $2^{6\cdot4}$. Therefore
\begin{align}
 |D_f| &\le 2^{24}\prod_v\pi_{f(v)}
                   \prod_{uv\in E(H)}w_{f(u)f(v)}\notag\\
       &\le 2^{24}\mathcal Z^{-N_H}
                \exp\{\rho(\cQ(f)-m_H L_*)\}.               \label{eq:crude}
\end{align}
Here we used \eqref{eq:off} and \eqref{eq:on}. A maximizing
assignment respects the classes. If it is not admissible,
\eqref{eq:off} gives $D_f=0$.

For an admissible $f$, equal types occur precisely on the two
central steps of colour $i$ for each odd $a_i$ (one on each path).
Using Lemma~\ref{lem:middle} in the first line of \eqref{eq:crude}
gives the common weight
\begin{equation}\label{eq:common}
 W_0:=\prod_v\pi_{f(v)}\prod_{uv\in E(H)}w_{f(u)f(v)}
   =\mathcal Z^{-N_H}e^{\rho(Q_*-m_H L_*)}
              m^{-m_H}\!\!\prod_{i:\,a_i\ {\rm odd}}\!\!N_i^2 .
\end{equation}
After factoring out $W_0$, a step between distinct types uses the
array of its unique allowed pair, and an equal-type step uses
$C_{e,+1,+1}$. No sum over column choices remains.

For a translation of the roles, the six paths use their correct
original edges up to the same permutation. By the uniqueness of
the face labels proved at the end of Section~\ref{sec:half} and
our choice of one negative incidence, we have
\[
                   D_f=-W_0(\theta^2/4)^{m_H}.
\]
For a constant role map, we use only $|D_f|\le2^{24}W_0$.
Lemma~\ref{lem:flow} therefore gives
\begin{equation}\label{eq:gaps}
 \sum_{f:\,\cQ(f)=Q_*}D_f
 \le -4\ell^2 W_0\left(\ell(\theta^2/4)^{m_H}-2^{24}\right).
\end{equation}

Fix, for instance, $\theta=1/2$, then take an odd prime $\ell$
making the parentheses positive. The type set is now fixed.
For each $f$ of lower score, division of \eqref{eq:crude} by
\eqref{eq:common} bounds $|D_f|/W_0$ by a fixed constant times
$\exp(-\rho(Q_*-\cQ(f)))$. There are only finitely many such $f$.
Take $\rho$ large enough that their sum in absolute value is less
than half the magnitude of the right side of \eqref{eq:gaps}.
We fix $\rho$ at this value; we do not take a limit in which
$W_0$ might go to zero.

Now $\sum_f D_f<0$. If necessary multiply every $r_{x\alpha}$
in \eqref{eq:B} by the same fixed number $\kappa\in(0,1)$.
Every nonempty term uses all $m_H$ steps, so this multiplies it
by $\kappa^{2m_H}$, without changing the empty term or the Markov
property. We can thus arrange $-\sum_f D_f=\eta\in(0,1)$.
Only now let $q$ grow, keeping $D$ fixed as in
Lemma~\ref{lem:fourpoint}. Equation~\eqref{eq:total} proves
\eqref{eq:deficit}.

\subsection{Long paths}

\begin{proof}[Proof of \eqref{eq:mix}]
Consider a path of fixed length $s>g$ with specified endpoint
states. First condition on the internal types, then sample the
mixture and sign choices step by step. Each of the six matrix
coordinates gives a convolution of $s$ factors, each either $J$
or some $K_\zeta$. A single $J$ makes this convolution identically
one; otherwise a rank-$k$ frequency has coefficient of modulus
$q^{-Dks/g}$ by \eqref{eq:fourier}. By \eqref{eq:rankcount}, for
large $q$ there are at most $2q^{Dk}$ symmetric matrices of
rank $k$, uniformly for $1\le k\le D$. Fourier inversion
therefore bounds the pointwise error in each coordinate by
\[
                2\sum_{k=1}^D q^{-Dk(s/g-1)}=o(1).
\]
The constant coefficient is one even conditional on the endpoint
types. Multiplication over the six coordinates and averaging over
the choices preserve the uniform estimate. This proves
\eqref{eq:mix} and completes Theorem~\ref{thm:kernel}.
\end{proof}

\section{Cycle rank and subdivisions of larger graphs}\label{sec:topology}

The two remaining theorems look in opposite directions. First we
remove cycles and ask how soon failure is possible. Then we keep
the four junctions and allow additional paths in the source.

\subsection{The positive side at cycle rank at most two}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
The graph in Figure~\ref{fig:graph} has cycle rank $24-22+1=3$.
It remains to show that every bipartite graph of cycle rank at most
two is Sidorenko. This suffices: applying the edge-density condition
to the entire host shows that every Sidorenko graph is KNRS,
and the regular version follows at once.

For comparison, Sidorenko \cite[Corollaries 6.4 and 6.7]{Sid}
proved bounds for trees, unicyclic graphs and bicyclic graphs on
doubly nonnegative kernels. We need the ordinary inequality for
bipartite patterns, without a positivity assumption on the spectrum.
By the symmetric regularization theorem of Coregliano
and Razborov \cite[Theorem 8.2]{CR}, it suffices to prove the
inequality on regular symmetric graphons. More precisely, a
positive constant times the usual lower bound on every regular
graphon implies the full symmetric Sidorenko inequality. Here the
constant will be one. For a regular graphon of positive degree
divide by that degree to obtain a bounded Markov kernel. Degree
zero is trivial. We may work on a finite probability space:
averaging over pairs of cells of finer and finer dyadic partitions
preserves symmetry and the row means and converges in $L^1$.
For clarity, convergence follows by first approximating the bounded
kernel by a dyadic step function and using $L^1$ contraction of
averaging. With a common bound $K\ge1$, telescoping the product
on $m$ edges costs at most $mK^{m-1}$ times the $L^1$ error.
Mixing in an arbitrarily small proportion of $J$ lets us assume
strict positivity.

Counts multiply over components. For a connected source, deleting
a leaf preserves the count by the row sums. Trees thus give one.
If the remaining graph is nonempty with minimum degree two, then
\[
       \sum_x(\deg(x)-2)=2(\beta-1)\le2 .
\]
Besides a single cycle, the possibilities are two cycles meeting
in a vertex, two cycles joined by a path, and three internally
disjoint paths with the same two endpoints. Indeed, one vertex
of degree four pairs its four incident ends into two returning
paths. With two vertices of degree three, either all three paths
run between them, or one returns at each end and one connects them.

Every cycle here is even. A cycle of length $2k$ with one vertex
fixed at $x$ contributes
\[
              P^{2k}(x,x)=\E_y P^k(x,y)^2\ge1 .
\]
This deals also with two cycles meeting at a vertex or joined by
a path, since the connecting path has integral one.

For the remaining graph take the shortest path length $a$.
The other lengths are $a+2j$ and $a+2k$ with $j,k\ge0$ by
bipartiteness. Use $P^a(x,y)$ as a probability density on the
two endpoints. For fixed $x$ let $f=P^a(x,\cdot)$, and let $P^0$
act as the identity. Concavity of the logarithm, self-adjointness
and convexity of $t\log t$ give
\[
 \ip{f}{\log(P^{2j} f)}
 \ge\ip{f}{P^j\log(P^j f)}
 =\ip{P^j f}{\log(P^j f)}\ge0.
\]
Here the first inequality uses that $P^j$ averages with row mass
one, and the last uses $\E P^j f=1$. Since $(P^{2j}f)(y)$ is
$P^{a+2j}(x,y)$, averaging in $x$ gives a nonnegative expected
logarithm under our endpoint law. The same holds for $k$.
Jensen's inequality applied to the exponential of the sum of
the two logarithms gives the required count:
\[
              \E_{x,y} P^a(x,y)P^{a+2j}(x,y)P^{a+2k}(x,y)\ge1. \qedhere
\]
\end{proof}

\subsection{Keeping a single subdivision for all multipliers}

\begin{proof}[Proof of Theorem~\ref{thm:minor}]
From a minor model of $K_4$ in $R$, choose one edge for each
adjacent pair of branch sets. Within each branch set take a tree
joining the three endpoints of the selected edges and mark their
median, the unique vertex on all three pairwise paths. If endpoints
coincide, use the repeated endpoint. The three arms to the median
have disjoint interiors, allowing arms of length zero. Joining
the arms by the selected edges produces a subdivision $R_0$ of
$K_4$ as a subgraph of $R$.

Choose an integer $d_0$ so large that each of the six chains in
$R_0$ can be assigned total length $3d_0,4d_0$ or $5d_0$ according
to its matching, with each of its original edges receiving at
least $M$. This is possible by first assigning $M$ per edge and
putting the surplus on one edge of each chain. The new core is
$H(3d_0,4d_0,5d_0)$ of girth $g_0=12d_0$. Fix a proper two-colouring
of it and give arbitrary colours to the remaining original vertices
of $R$. For each edge outside $R_0$ take length greater than $g_0$
and at least $M$, even for endpoints of the same colour and odd
otherwise. The resulting $R'$ is bipartite. No choices here depend
on the multiplier $n$.

Fix $n\ge1$. The core of $S_n(R')$ now has lengths
$3nd_0,4nd_0,5nd_0$. Take the kernel sequence of
Theorem~\ref{thm:kernel} for this triple. Integrate first over the
internal vertices on each path replacing an edge outside $R_0$.
Its length $s$ exceeds $ng_0$, so the resulting factor
$P_j^s(x,y)$ is $1+o(1)$ uniformly in the endpoint states,
by \eqref{eq:mix}. There are only finitely many such factors.
Since the core integrand is nonnegative we may bound their product
above and below before any further integration. Thus
\[
 t(S_n(R'),P_j)=(1+o(1))\,t(H(3nd_0,4nd_0,5nd_0),P_j)
                           \longrightarrow 1-\eta_n<1 .
\]
Choose a single sufficiently large $j$ and apply
Proposition~\ref{prop:transfer}. This also works if other components
of $R$ are present.
\end{proof}

\Needspace{16\baselineskip}
\section*{Statement of AI use.}
\addcontentsline{toc}{section}{Statement of AI use}
Under the authors' guidance, ChatGPT 6.3 Astra developed the
constructions and results and wrote this first preprint.
The authors are preparing a new version with an improved presentation
to replace it.

\step{Formal verification}
Theorems~\ref{thm:example}--\ref{thm:minor},
Corollary~\ref{cor:fail} and Proposition~\ref{prop:transfer} have been
formalized in Lean~4.30.0 with Mathlib~v4.30.0. The formalization
includes all three limits in Theorem~\ref{thm:kernel} for the same
sequence of kernels, the centred moments for every nonempty edge set,
the subdivision counterexamples in Section~\ref{sec:intro} and the
treewidth bound following Theorem~\ref{thm:minor}. The proofs use
only Lean's standard axioms of propositional
extensionality, choice and quotient soundness.

Section~\ref{sec:fourpoint} follows the direct matrix argument developed
in the formalization. Some proofs differ from those given here.
For example, the Lean proof of \eqref{eq:mix} averages the choices
before composing the kernels. The verification applies to the formal
statements and proofs, not to the text line by line.

The Lean certificate is available at
{\urlstyle{same}\url{https://github.com/Yazum/knrs-counterexamples}}.


\clearpage
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{\refname}
\small\raggedright
\setlength{\itemsep}{2.5pt}
\setlength{\parskip}{0pt}
\newcommand{\axref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\bibitem{Bod}
H. L. Bodlaender,
\href{https://doi.org/10.1016/S0304-3975(97)00228-4}
{\emph{A partial $k$-arboretum of graphs with bounded treewidth}},
Theoret. Comput. Sci. \textbf{209} (1998), 1--45.

\bibitem{BSW}
D. Brada\v c, B. Sudakov and Y. Wigderson,
\emph{Counting subgraphs in locally dense graphs},
\axref{2406.12418v1}.

\bibitem{CLM}
H. Chen, Y. Lin and J. Ma,
\emph{Kohayakawa--Nagle--R\"odl--Schacht conjecture for subdivisions},
\axref{2407.10861v2}.

\bibitem{CKLL}
D. Conlon, J. H. Kim, C. Lee and J. Lee,
\emph{Some advances on Sidorenko's conjecture},
\axref{1510.06533v2}.

\bibitem{CR}
L. N. Coregliano and A. A. Razborov,
\emph{Biregularity in Sidorenko's conjecture},
\axref{2108.06599v2}.

\bibitem{ILL}
S. Im, R. Li and H. Liu,
\href{https://doi.org/10.1017/S0963548325100242}
{\emph{Sidorenko's conjecture for subdivisions and theta substitutions}},
Combin. Probab. Comput. \textbf{35} (2026), 269--279.

\bibitem{KM}
S. Kiefer and B. D. McKay,
\href{https://doi.org/10.4230/LIPIcs.ICALP.2020.73}
{\emph{The iteration number of colour refinement}},
ICALP 2020, LIPIcs \textbf{168} (2020), 73:1--73:19.

\bibitem{KNRS}
Y. Kohayakawa, B. Nagle, V. R\"odl and M. Schacht,
\href{https://doi.org/10.1016/j.jctb.2009.05.005}
{\emph{Weak hypergraph regularity and linear hypergraphs}},
J. Combin. Theory Ser. B \textbf{100} (2010), 151--160.
\href{https://www.math.uni-hamburg.de/home/schacht/2010/weak_reg.pdf}
{Author version}, Question 1, p.~9.

\bibitem{Lee}
J. Lee,
\href{https://doi.org/10.1002/rsa.20974}
{\emph{On some graph densities in locally dense graphs}},
Random Structures \& Algorithms \textbf{58} (March 2021), no.~2, 322--344.

\bibitem{Li}
R. Li,
\emph{Some advances on the Kohayakawa--Nagle--R\"odl--Schacht
conjecture}, \axref{2612.09732v1}.

\bibitem{OA}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/A-counterexample-to-Sidorenkos-conjecture-September-23-2026/paper.pdf}
{\emph{A counterexample to Sidorenko's conjecture}},
23 September 2026.

\bibitem{Sid91}
A. F. Sidorenko,
\href{https://www.mathnet.ru/eng/dm804}
{\emph{Inequalities for functionals generated by bipartite graphs}},
Diskretnaya Matematika \textbf{3} (1991), no.~3, 50--65 (in Russian);
English translation, Discrete Math. Appl. \textbf{2} (1992), 489--504.

\bibitem{Sid93}
A. Sidorenko,
\href{https://doi.org/10.1007/BF02988307}
{\emph{A correlation inequality for bipartite graphs}},
Graphs Combin. \textbf{9} (1993), 201--204.

\bibitem{Sid}
A. Sidorenko,
\href{https://doi.org/10.37236/8947}
{\emph{Inequalities for doubly nonnegative functions}},
Electron. J. Combin. \textbf{28} (2021), no.~1, P1.32.

\end{thebibliography}
\end{document}